\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{mathrsfs}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hypertexnames=false,pdftitle={Poisson Approximation for the Total Number of Fixed Points of Endpoint-Regular Luce Permutations},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newtheorem{definition}[theorem]{Definition}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Ee}{\mathbb E}

\newcommand{\one}{\mathbf 1}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\Exp}{\operatorname{Exp}}

\newcommand{\Var}{\operatorname{Var}}

\newcommand{\dd}{\,d}

\title{Poisson Approximation for the Total Number of Fixed Points of Endpoint-Regular Luce Permutations}
\author{Christopher D. Long}
\date{1 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For uniformly endpoint-regularly varying Luce arrays, the global fixed-point count is within $O((\log n)^{-1/2})$ in total variation of a Poisson law with its exact mean. The mean is asymptotic to $c_\gamma\log n$, giving a centered normal limit. The proof uses a rank transposition, an approximate Palm law and a one-dimensional endpoint saddle. For Sukhatme weights it yields a quantitative distributional approximation in the divergent-mean case asked about by Borga, Chatterjee and Diaconis.
\end{abstract}
\tableofcontents
\section{Provenance}
The source of the original arguments is the Luce boundary-cycle manuscript
preserved in the repository at archive \texttt{6178a99}. The paper uses
mixed human- and AI-written text. Human understanding covers part of the
contribution. GPT and Claude were used during development, and Codex assisted
with the proof audit and revision.

\section{Relation to current work}
Chatterjee, Diaconis, and Kim \cite[Section~1, p.~140]{CDK2024} ask for
the laws of fixed points and cycles of Luce permutations. The endpoint
results below give asymptotic answers for the stated rate class.
Borga, Chatterjee, and Diaconis \cite[Section~5.2]{BCD2026} ask about
Sukhatme fixed points in the divergent-mean regime. Sellke and Wang
\cite[Theorem~1.6 and Corollary~1.9]{SellkeWang2026} prove Gaussian
limits with explicit leading logarithmic centering for sampled power
profiles and Sukhatme weights. Theorem~\ref{thm:sharp-global-tv}
here instead proves a total-variation Poisson approximation with its
\emph{exact} mean and an error bound, under the uniformly endpoint-regular
triangular-array hypothesis. Its approximate-Palm rank-transposition
argument supplies a different route and a stronger distributional
approximation on the common class. Exact-mean centering must be retained:
the asymptotic equivalence of the mean to $c_\gamma\log n$ alone does not
justify centering a Gaussian limit by that leading term.

\section{Model and endpoint assumptions}\label{sec:endpoint-fixed-universality}

We use terminal rate coordinates.  Put
\[
        \lambda_{n,a}=\theta_{n,n+1-a},
        \qquad 1\le a\le n,
\]
so that terminal coordinate \(a\) is label \(n+1-a\).  Let
\[
        T_{n,a}\sim\Exp(\lambda_{n,a}),
        \qquad
        \tau_n(a)=1+\sum_{b\ne a}\one_{\{T_{n,b}>T_{n,a}\}}
        =n+1-\sigma_n(n+1-a).
\]
Thus $\tau_n$ is conjugate to $\sigma_n$ by the reversal permutation and has
the same cycle counts.  In Gumbel variables
\[
        Y_{n,a}=\log \lambda_{n,a}+G_a,
\]
the fixed-point indicator is
\[
        I_{n,a}=\one\left\{
        \sum_{b\ne a}\one_{\{Y_{n,b}<Y_{n,a}\}}=a-1
        \right\}.
\]
Indeed, label \(n+1-a\) is fixed exactly when there are \(a-1\) labels below
it in priority order.  We write
\[
        F_n=\sum_{a=1}^n I_{n,a}=C_1(\sigma_n)
\]
inside this section.

Multiplying all rates by a common deterministic factor adds the same constant to
all priorities and does not change the Luce order.  The following definition
therefore fixes a convenient normalization.

\begin{definition}[Uniform endpoint regular variation]\label{def:endpoint-rv}
The terminal rate array \((\lambda_{n,a})_{1\le a\le n}\) is
\emph{uniformly endpoint regularly varying with index \(\gamma>0\)} if there
exist positive constants \(s_n\), a constant \(C_0>0\), and a positive
measurable slowly varying function \(L\) at infinity such that the normalized
rates
\[
        \bar\lambda_{n,a}=s_n\lambda_{n,a}
\]
satisfy the following conditions.

\begin{enumerate}[label=(ER\arabic*)]
\item For every sequence \(A_n\to\infty\) with \(A_n=o(n)\),
\[
        \sup_{1\le a\le A_n}
        \left|
        \frac{\bar\lambda_{n,a}}
        {C_0(a/n)^\gamma L(n/a)}-1
        \right|\longrightarrow0.
\]
\item For every \(\delta>0\), there are constants
\(0<c_\delta<C_\delta<\infty\) such that
\[
        c_\delta\le \bar\lambda_{n,a}\le C_\delta,
        \qquad \delta n\le a\le n,
\]
for all sufficiently large \(n\).
\item The normalized terminal rates are nondecreasing:
\[
        \bar\lambda_{n,1}\le\bar\lambda_{n,2}
        \le\cdots\le\bar\lambda_{n,n}.
\]
\end{enumerate}
\end{definition}

A common multiplication of all rates does not change the Luce order.  We
therefore replace \(\lambda_{n,a}\) by \(\bar\lambda_{n,a}\) throughout this
section and suppress the bar.  We use repeatedly the uniform convergence
theorem and Potter bounds for slowly varying functions in the forms of
Bingham, Goldie, and Teugels \cite[Theorems~1.2.1 and~1.5.6]{BGT1987}.

For example, suppose \(\lambda_{n,a}=f(1-a/n)\), where
\[
        f(1-u)\sim C_0u^\gamma L(1/u),\qquad u\downarrow0,
\]
where \(f\) is bounded above and below away from zero on every compact
subinterval of \([0,1)\), and where the function
\(u\mapsto f(1-u)\) is nondecreasing on \((0,1]\).  Then the sampled array
satisfies Definition \ref{def:endpoint-rv}.  The global monotonicity in this
example is intentional: eventual endpoint monotonicity alone would not imply
condition \textup{(ER3)} for the full triangular array.

\begin{lemma}[The endpoint partial-sum bound is automatic]\label{lem:endpoint-partial-sum}
Under Definition \ref{def:endpoint-rv}, there is $c_\Sigma>0$ such that, for
all sufficiently large $n$,
\[
        \sum_{b=1}^a\lambda_{n,b}
        \ge c_\Sigma a\lambda_{n,a},
        \qquad 1\le a\le n.
\]
\end{lemma}

\begin{proof}
Suppose otherwise.  Then there are $n_k\to\infty$ and $a_k\in[n_k]$ such that
\[
        \frac{\sum_{b\le a_k}\lambda_{n_k,b}}
        {a_k\lambda_{n_k,a_k}}\longrightarrow0.
\]
Pass to a subsequence.  If $(a_k)$ is bounded, the ratio is at least $1/a_k$,
a contradiction.  Assume therefore that $a_k\to\infty$.

If $a_k/n_k\to0$, uniform endpoint regular variation and Potter bounds give
\[
        \frac1{a_k}\sum_{b=1}^{a_k}
        \frac{\lambda_{n_k,b}}{\lambda_{n_k,a_k}}
        \longrightarrow\int_0^1x^\gamma\dd x
        =\frac1{\gamma+1}.
\]
For completeness, on $\varepsilon a_k\le b\le a_k$ this is an ordinary
Riemann sum by the uniform convergence theorem for slowly varying functions.
On $b<\varepsilon a_k$, Potter's bound gives
$\lambda_{n_k,b}/\lambda_{n_k,a_k}\le C(b/a_k)^{\gamma/2}$, so the omitted
part is $O(\varepsilon^{1+\gamma/2})$.  Letting $\varepsilon\downarrow0$ proves
the display, again a contradiction.

The remaining case has $a_k\ge\delta n_k$ for some $\delta>0$.  By
monotonicity and (ER2),
\[
        \sum_{b=1}^{a_k}\lambda_{n_k,b}
        \ge\sum_{b=\lceil a_k/2\rceil}^{a_k}\lambda_{n_k,b}
        \ge \frac{a_k}{2}c_{\delta/2},
\]
whereas $\lambda_{n_k,a_k}\le C_\delta$.  The ratio is therefore bounded below
by $c_{\delta/2}/(2C_\delta)>0$, the final contradiction.
\end{proof}

Set
\[
        A_\gamma=\Gamma(1+1/\gamma),
        \qquad
        K_\gamma=A_\gamma^\gamma,
        \qquad
        c_\gamma=\gamma K_\gamma e^{-K_\gamma}.
\]

\begin{lemma}[Weighted regularly varying terminal sums]
\label{lem:endpoint-rv-sums}
Assume Definition \ref{def:endpoint-rv}.  Let \(a=a_n\to\infty\) with
\(a=o(n)\).  For every fixed integer \(m\ge0\), put
\[
J_{\gamma,m}(\kappa)
 =\int_0^\infty x^{m\gamma}e^{-\kappa x^\gamma}\dd x
 =\frac1\gamma\Gamma\!\left(m+\frac1\gamma\right)
  \kappa^{-m-1/\gamma}.
\]
Then, uniformly for \(\kappa\) in compact subintervals of \((0,\infty)\),
\[
\sum_{b=1}^n
\left(\frac{\lambda_{n,b}}{\lambda_{n,a}}\right)^m
\exp\left(-\kappa\frac{\lambda_{n,b}}{\lambda_{n,a}}\right)
 =aJ_{\gamma,m}(\kappa)(1+o(1)).
\tag{8.1}\label{eq:endpoint-weighted-sums}
\]
The same assertion holds after deleting any fixed number of summands, uniformly
in the deleted indices.  In particular,
\[
\sum_{b=1}^n
\exp\left(-\kappa\frac{\lambda_{n,b}}{\lambda_{n,a}}\right)
 =aA_\gamma\kappa^{-1/\gamma}(1+o(1)),
\tag{8.2}\label{eq:endpoint-sum-zero}
\]
\[
\sum_{b=1}^n
\frac{\lambda_{n,b}}{\lambda_{n,a}}
\exp\left(-\kappa\frac{\lambda_{n,b}}{\lambda_{n,a}}\right)
 =\frac{aA_\gamma}{\gamma}
 \kappa^{-1-1/\gamma}(1+o(1)),
\tag{8.3}\label{eq:endpoint-sum-one}
\]
and, with
\(p_{n,b}(\kappa)=
\exp(-\kappa\lambda_{n,b}/\lambda_{n,a})\),
\[
\sum_{b=1}^n p_{n,b}(\kappa)(1-p_{n,b}(\kappa))
 =aA_\gamma\kappa^{-1/\gamma}
 (1-2^{-1/\gamma})(1+o(1)).
\tag{8.4}\label{eq:endpoint-variance-sum}
\]
\end{lemma}

\begin{proof}
Fix a compact interval
\([\kappa_-,\kappa_+]\Subset(0,\infty)\), and put
\[
        z_n=\frac na\longrightarrow\infty,
        \qquad
        R_n=\bigl(\log(e+z_n)\bigr)^{4/\gamma},
        \qquad
        B_n=\lceil aR_n\rceil.
\]
Since \(R_n=o(z_n)\), one has \(B_n=o(n)\).  Definition
\ref{def:endpoint-rv} therefore applies uniformly to all indices at most
\(B_n\).

Fix \(0<\varepsilon<1<R<\infty\).  On
\(\varepsilon a\le b\le Ra\), the uniform convergence theorem for slowly
varying functions gives
\[
        \frac{\lambda_{n,b}}{\lambda_{n,a}}
        =\left(\frac ba\right)^\gamma(1+o(1))
\]
uniformly.  Hence the contribution of this range to the left-hand side of
\eqref{eq:endpoint-weighted-sums}, divided by \(a\), converges uniformly in
\(\kappa\in[\kappa_-,\kappa_+]\) to
\[
        \int_\varepsilon^R x^{m\gamma}e^{-\kappa x^\gamma}\dd x.
\]
The range \(b<\varepsilon a\) contains at most \(\varepsilon a\) terms, and
\[
        \sup_{x\ge0,\,\kappa\in[\kappa_-,\kappa_+]}
        x^m e^{-\kappa x}<\infty.
\]
Its normalized contribution is therefore \(O_m(\varepsilon)\).

It remains to control the upper tail without applying regular variation at a
fixed positive fraction of \(n\).  Potter bounds, with exponent
\(\gamma/2\), imply that for all sufficiently large \(n\), uniformly for
\(Ra<b\le B_n\),
\[
 c\left(\frac ba\right)^{\gamma/2}
 \le \frac{\lambda_{n,b}}{\lambda_{n,a}}
 \le C\left(\frac ba\right)^{3\gamma/2}.
\]
Consequently the normalized contribution of this range is at most
\[
 C_m\int_R^\infty
 x^{3m\gamma/2}\exp(-c\kappa_-x^{\gamma/2})\dd x+o(1),
\]
which tends to zero as \(R\to\infty\).

For \(b>B_n\), monotonicity and the preceding Potter lower bound give
\[
 \frac{\lambda_{n,b}}{\lambda_{n,a}}
 \ge \frac{\lambda_{n,B_n}}{\lambda_{n,a}}
 \ge cR_n^{\gamma/2}
 =c\bigl(\log(e+z_n)\bigr)^2.
\]
Therefore
\[
\begin{aligned}
&\frac1a\sum_{b>B_n}
 \left(\frac{\lambda_{n,b}}{\lambda_{n,a}}\right)^m
 e^{-\kappa\lambda_{n,b}/\lambda_{n,a}}\\
&\qquad\le z_n
 \sup_{x\ge c(\log(e+z_n))^2}x^m e^{-\kappa_-x}
 \longrightarrow0.
\end{aligned}
\]
Letting first \(n\to\infty\), then \(\varepsilon\downarrow0\) and
\(R\uparrow\infty\), proves \eqref{eq:endpoint-weighted-sums}.  A fixed
deleted summand is bounded uniformly by
\(\sup_{x\ge0}x^m e^{-\kappa_-x}\), so finitely many deletions change the sum
by \(O(1)=o(a)\).  The special cases
\eqref{eq:endpoint-sum-zero}--\eqref{eq:endpoint-sum-one} follow from
\(J_{\gamma,0}(\kappa)=A_\gamma\kappa^{-1/\gamma}\) and
\(J_{\gamma,1}(\kappa)=A_\gamma\kappa^{-1-1/\gamma}/\gamma\).
Finally, \eqref{eq:endpoint-variance-sum} is the difference of
\eqref{eq:endpoint-sum-zero} at \(\kappa\) and at \(2\kappa\).
\end{proof}

\begin{theorem}[Leading fixed-point mean]\label{thm:endpoint-fixed-universality}
Set $p_{n,a}=\Pp(I_{n,a}=1)$ and $m_n=\Ee F_n$. Then $m_n\sim c_\gamma\log n$.
\end{theorem}
\begin{proof}
For $\log n\le a\le n/(\log n)^{2K_0+1}$ with
$K_0>4/\gamma$, Lemmas~\ref{lem:endpoint-rv-sums} and
\ref{lem:global-one-saddle} give $p_{n,a}=(c_\gamma+o(1))/a$
uniformly: the scaled saddle tends to $K_\gamma$ and the slope
in scaled time is $(1+o(1))a/(\gamma K_\gamma)$. The complement has
harmonic mass $O(\log\log n)$ and $p_{n,a}\le C/a$ follows from the
one-step deletion bound in Lemma~\ref{lem:endpoint-partial-sum}.
\end{proof}

\section{A uniform Poisson approximation}\label{sec:sharp-global}
\begin{lemma}[Rate comparison on the entire array]\label{lem:full-array-potter}
Assume \textup{(ER1)} and \textup{(ER2)} of Definition~\ref{def:endpoint-rv}.
For each $0<\beta<\gamma$ there are $c,C>0$ such that, for all sufficiently
large $n$ and $1\le a\le b\le n$,
\[
 c(b/a)^{\gamma-\beta}\le\lambda_{n,b}/\lambda_{n,a}
                         \le C(b/a)^{\gamma+\beta}.
\]
\end{lemma}
\begin{proof}
Write $R_{n,a}$ for the ratio in \textup{(ER1)}. There is a fixed
$\delta>0$ such that $1/2\le R_{n,a}\le 2$ for every $a\le\delta n$ and
all large $n$. Otherwise, choosing successively $n_k\ge k^2$ and
$a_k\le n_k/k$ where the bound fails contradicts \textup{(ER1)}:
take $A_{n_k}=\max(a_k,\lfloor\sqrt{n_k}\rfloor)$ and
$A_n=\lfloor\sqrt n\rfloor$ elsewhere. Shrink $\delta$ so that
$1/\delta$ exceeds the threshold in Potter's bound
\cite[Theorem~1.5.6]{BGT1987}. With $d_n=\lfloor\delta n\rfloor$,
that bound gives the two inequalities for $a\le b\le d_n$.
For $d_n\le a\le b\le n$, \textup{(ER2)} bounds both rate ratios and
$b/a\le2/\delta$. A pair straddling $d_n$ is handled by multiplying
the two comparisons at $d_n$.
\end{proof}

Here and below $d_{\TV}(P,Q)=\sup_B|P(B)-Q(B)|$. The rank transposition
has Jacobian one on each rank chamber. Summing over the possible partner
gives the pushforward density of Lemma~\ref{lem:swap-likelihood}.
For a Palm event $H$, this yields
$p_{n,a}\Ee[R_a\one_H\mid I_{n,a}=1]=\nu_a(H)$, including
$p_{n,a}\Ee[R_a\mid I_{n,a}=1]=1$ on the full space.
The Stein factors used below appear in Lemma~\ref{lem:approx-palm-stein}.

\begin{theorem}[Exact-mean total-variation rate]\label{thm:sharp-global-tv}
Under Definition~\ref{def:endpoint-rv}, writing $m_n=\Ee F_n$,
\[
 d_{\TV}(\mathcal L(F_n),\Pois(m_n))=O(m_n^{-1/2})=O((\log n)^{-1/2}).
\]
\end{theorem}
\begin{proof}
We give the changes to the quantitative saddle and Palm estimates in
Section~\ref{sec:global-endpoint-poisson}. In Lemma~\ref{lem:global-endpoint-package}
use $U=\lfloor n/4\rfloor$ and $V=n$. Lemma~\ref{lem:full-array-potter} with
$\beta=\gamma/2$ gives (i) and (ii) on the entire row.
For $A_0\le a\le U$, the interval $[a/2,2a]$ is available and gives the
same lower saddle bracket with fixed margin. For $b<a$ the upper sum at
$\kappa\ge1$ is at most $Ca\kappa^{-1/(\gamma+\beta)}$ by integration
from zero. For $b\ge a$, sum $\exp[-c\kappa(b/a)^\beta]$ by integration,
including its first term, to obtain $Ca\kappa^{-1/\beta}$. This gives
the upper bracket. Dyadic summation as in (iv) now covers every $b$;
$[a,2a]$ gives the lower sums and the Bernoulli block in (v).
Thus the likelihood-ratio tail, the one-dimensional saddle (including
deleting one summand), and the swap--Palm bound of
Proposition~\ref{prop:swap-palm} hold with the same form uniformly on
$[A_0,U]$. Their proofs use the cutoff through (i)--(v) alone.
Consequently $\sum_{a\le U}p_{n,a}\varepsilon_{n,a}=O(1)$ by the
summable bound of that proposition. Above $U$, the bound
$p_{n,a}\le C/a$ and $\varepsilon_{n,a}\le1$ gives another $O(1)$.

For completeness, write $q_{n,a}$ for the probability that $a$ belongs to
a two-cycle. The first range of the proof of Lemma~\ref{lem:two-cycle-sum}
now covers every pair $s<\ell$. Lemma~\ref{lem:two-cycle-bound} and the
global lower rate comparison bound the weighted sum by
\[
 C\sum_{s=1}^n\sum_{\ell>s}
 \min\left\{\frac1{s^2\ell},\frac{s^{\beta-1}}{\ell^{1+\beta}}\right\}
 \le C'\sum_{s\ge1}\frac{1+\log(s+1)}{s^2}<\infty ,
\]
by splitting at $\ell=s^{1+1/\beta}$; also
$\sum_a p_{n,a}^2=O(1)$. The count-change and Palm terms in
Lemma~\ref{lem:approx-palm-stein} are therefore $O(m_n^{-1})$ and
$O(m_n^{-1/2})$, respectively. Lemma~\ref{lem:global-mean-order}
gives the stated rate.
\end{proof}
% BEGIN ARCHIVED BLOCK: global-endpoint-poisson
\section{Global endpoint Poisson approximation}\label{sec:global-endpoint-poisson}

The local point-process theorem and the fixed-order factorial moments do not, by
themselves, imply a Poisson approximation for the total fixed-point count, whose
mean diverges like $c_\gamma\log n$.  We now prove the global approximation in
total variation.  The argument uses an approximate Palm coupling: to force a
specified terminal coordinate $a$ to be fixed, we interchange its clock with the
clock currently occupying terminal rank $a$.  This changes the total number of
fixed points only through the intended point and, exceptionally, a two-cycle.

Retain the notation of Section \ref{sec:endpoint-fixed-universality}.  Thus
$T_{n,a}\sim\Exp(\lambda_{n,a})$ are independent,
\[
        \tau_n(a)=1+\sum_{b\ne a}\one_{\{T_{n,b}>T_{n,a}\}},
        \qquad
        I_{n,a}=\one_{\{\tau_n(a)=a\}},
        \qquad
        F_n=\sum_{a=1}^n I_{n,a}.
\]
Put
\[
        p_{n,a}=\Pp(I_{n,a}=1),
        \qquad
        m_n=\Ee F_n=\sum_{a=1}^n p_{n,a}.
\]

\begin{theorem}[Global endpoint Poisson approximation]\label{thm:global-endpoint-poisson}
Assume Definition \ref{def:endpoint-rv}.  Then
\[
        d_{\TV}\bigl(\mathcal L(F_n),\Pois(m_n)\bigr)\longrightarrow0.
\]
More precisely,
\[
        d_{\TV}\bigl(\mathcal L(F_n),\Pois(m_n)\bigr)
        =O\!\left(\frac{\log\log n}{\sqrt{\log n}}\right).
\]
Since $m_n\sim c_\gamma\log n$, it follows that
\[
        \frac{F_n-m_n}{\sqrt{m_n}}\Rightarrow N(0,1).
\]
For the Sukhatme rates, this gives
\[
        d_{\TV}\bigl(\mathcal L(F_n),\Pois(\Ee F_n)\bigr)\to0,
        \qquad
        \Ee F_n\sim e^{-1}\log n.
\]
\end{theorem}

\subsection{An approximate-Palm Stein bound}

We first isolate the form of the Stein--Chen argument that will be used.  The
standard solution $f=f_B$ of the Poisson Stein equation satisfies
\[
        \|\Delta f\|_\infty\le\frac{1-e^{-\lambda}}{\lambda},
        \qquad
        \|f\|_\infty\le\min\{1,\lambda^{-1/2}\};
\]
see Barbour, Holst, and Janson \cite[Lemma I.1.1]{BHJ1992}.

\begin{lemma}[Stein bound with approximate Palm laws]\label{lem:approx-palm-stein}
Let $X_1,\ldots,X_N$ be indicators,
\[
        W=\sum_{i=1}^N X_i,
        \qquad p_i=\Ee X_i,
        \qquad \lambda=\Ee W>0.
\]
For every $i$ with $p_i>0$, let $Y^{(i)}$ be an integer-valued random variable
constructed on the same probability space as $W$, and put
\[
        \varepsilon_i=
        d_{\TV}\bigl(\mathcal L(Y^{(i)}),\mathcal L(W\mid X_i=1)\bigr).
\]
Indices with $p_i=0$ are omitted.  Then
\[
\begin{aligned}
 d_{\TV}(\mathcal L(W),\Pois(\lambda))
 &\le \frac{1-e^{-\lambda}}{\lambda}
        \sum_{i=1}^N p_i\Ee|W+1-Y^{(i)}|\\
 &\quad+2\min\{1,\lambda^{-1/2}\}
        \sum_{i=1}^N p_i\varepsilon_i.
\end{aligned}
\]
\end{lemma}

\begin{proof}
Fix $B\subset\mathbb Z_{\ge0}$, and let $f=f_B$ solve
\[
        \lambda f(k+1)-kf(k)
        =\one_{\{k\in B\}}-\Pp(\Pois(\lambda)\in B).
\]
Using
\[
        \Ee[Wf(W)]=\sum_i p_i\Ee[f(W)\mid X_i=1],
\]
we obtain
\[
\begin{aligned}
&\Pp(W\in B)-\Pp(\Pois(\lambda)\in B)\\
&\quad=\sum_i p_i\Bigl(
        \Ee\{f(W+1)-f(Y^{(i)})\}
        +\Ee f(Y^{(i)})-\Ee[f(W)\mid X_i=1]
        \Bigr).
\end{aligned}
\]
The first difference is bounded by
$\|\Delta f\|_\infty\Ee|W+1-Y^{(i)}|$, and the second by
$2\|f\|_\infty\varepsilon_i$.  Apply the displayed Stein factors and take the
supremum over $B$.
\end{proof}

\subsection{The terminal rank transposition}

Fix $n$ temporarily and suppress it from the notation.  The clock-tie set has
product-exponential measure zero.  On its complement, let $b_a(t)$ be the
unique label occupying terminal rank $a$, so that $\tau_t(b_a(t))=a$, and
define $\mathcal T_at$ by interchanging $t_a$ and $t_{b_a(t)}$.  Define
$\mathcal T_a$ arbitrarily, say as the identity, on the tie set.  Then label
$a$ has terminal rank $a$ in $\mathcal T_at$.

Let $\nu_a=\mathcal L(\mathcal T_aT)$, and let
$\mu_a^\star=\mathcal L(T\mid I_a=1)$ be the exact Palm law.

\begin{lemma}[Exact swap likelihood ratio]\label{lem:swap-likelihood}
For a configuration $t$ satisfying $I_a(t)=1$, put
\[
        R_a(t)=\sum_{b=1}^n
        \exp\{-(\lambda_a-\lambda_b)(t_b-t_a)\}.
\]
If
\[
        f(t)=\prod_{j=1}^n\lambda_j e^{-\lambda_jt_j}
\]
is the product-exponential density, then
\[
        \frac{\dd\nu_a}{\dd t}
        =\one_{\{I_a=1\}}f(t)R_a(t),
        \qquad
        \frac{\dd\mu_a^\star}{\dd t}
        =\frac{\one_{\{I_a=1\}}}{p_a}f(t).
\]
Consequently,
\[
        \Ee[R_a\mid I_a=1]=p_a^{-1}
\]
and
\[
        d_{\TV}(\nu_a,\mu_a^\star)
        =\frac12\Ee\bigl[|p_aR_a(T)-1|\mid I_a=1\bigr].
\]
\end{lemma}

\begin{proof}
For $1\le b\le n$, let
\[
        \mathcal R_{a,b}=\{t:b_a(t)=b\}
\]
inside the no-tie region, and let $S_{a,b}$ interchange coordinates $a$ and
$b$.  The sets $\mathcal R_{a,b}$ form a measurable partition.  For every
$t$ with $I_a(t)=1$, the unique preimage of $t$ lying in
$\mathcal R_{a,b}$ is $S_{a,b}t$: in that preimage label $b$ occupies rank
$a$, and the defining transposition returns $t$.  Coordinate transpositions
have Jacobian one, and
\[
        \frac{f(S_{a,b}t)}{f(t)}
        =\exp\{-(\lambda_a-\lambda_b)(t_b-t_a)\}.
\]
Changing variables separately on the rank chambers and summing over $b$ gives
the density of $\nu_a$.  The Palm density is immediate.  Integrating the
first density gives $p_a\Ee[R_a\mid I_a=1]=1$, and integrating the absolute
difference of the two densities gives the total-variation identity.
\end{proof}

\subsection{Uniform endpoint estimates}

Put $\beta=\gamma/2$.  Fix a constant $K_0>4/\gamma$, and define
\[
        h_n=K_0\log\log n,
        \qquad
        U_n=\lfloor ne^{-2h_n}\rfloor,
        \qquad
        V_n=\lfloor ne^{-h_n}\rfloor.
\]
Thus $U_n=n(\log n)^{-2K_0+o(1)}$ and
$V_n=n(\log n)^{-K_0+o(1)}$.  For $a\le U_n$, write
\[
        x_{a,b}=\frac{\lambda_{n,b}}{\lambda_{n,a}}.
\]
We use the uniform convergence theorem and Potter bounds for slowly varying
functions in the forms recorded in Bingham, Goldie, and Teugels
\cite[Theorems 1.2.1 and 1.5.6]{BGT1987}.

\begin{lemma}[Uniform endpoint package]\label{lem:global-endpoint-package}
There are constants $A_0<\infty$,
$0<\kappa_-<\kappa_+<\infty$, and $0<c<C<\infty$ such that, for all
sufficiently large $n$ and $A_0\le a\le U_n$, the following hold.

\begin{enumerate}[label=(\roman*)]
\item For $a\le b\le V_n$,
\[
        c(b/a)^\beta\le x_{a,b}
        \le C(b/a)^{\gamma+\beta},
\]
whereas for $1\le b\le a$,
\[
        c(b/a)^{\gamma+\beta}\le x_{a,b}
        \le C(b/a)^\beta.
\]

\item For $x\ge1$,
\[
        \#\{b\le V_n:x_{a,b}\le x\}
        \le Ca(1+x^{1/\beta}).
\]

\item Let
\[
        \mu_a(t)=\sum_{b\ne a}e^{-\lambda_{n,b}t}.
\]
There is a unique $t_a^*>0$ satisfying $\mu_a(t_a^*)=a-1$.  If
$\kappa_a^*=\lambda_{n,a}t_a^*$, then
\[
        \kappa_-\le\kappa_a^*\le\kappa_+.
\]

\item Uniformly for
$\kappa\in[\kappa_-/4,2\kappa_+]$ and $j=0,1,2,3,4$,
\[
        \sum_{b\ne a}x_{a,b}^{\,j}e^{-\kappa x_{a,b}}\le Ca.
\]
For $j=0,1,2$, the same sums are bounded below by $ca$.

\item At $t=t_a^*$,
\[
\begin{aligned}
        v_a(t)&=\sum_{b\ne a}e^{-\lambda_{n,b}t}
        (1-e^{-\lambda_{n,b}t})\asymp a,\\
        D_a(t)&=-\mu_a'(t)
        =\sum_{b\ne a}\lambda_{n,b}e^{-\lambda_{n,b}t}
        \asymp a\lambda_{n,a}.
\end{aligned}
\]
The same comparisons hold whenever
$\lambda_{n,a}t\in[\kappa_-/2,2\kappa_+]$.  Throughout this scaled
neighborhood, at least $ca$ Bernoulli parameters
$e^{-\lambda_{n,b}t}$ belong to a fixed compact subinterval of $(0,1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Uniform endpoint regular variation gives, uniformly for $a,b\le V_n=o(n)$,
\[
        x_{a,b}
        =\left(\frac ba\right)^\gamma
        \frac{L(n/b)}{L(n/a)}(1+o(1)).
\]
Potter's bound with exponent $\beta=\gamma/2$ gives both inequalities in
(i).  If $b\ge a$ and $x_{a,b}\le x$, the lower bound in (i) implies
$b\le Ca x^{1/\beta}$; adding the at most $a$ indices below $a$ proves (ii).

We next bracket the saddle.  Since $V_n/U_n=e^{h_n}\to\infty$, the interval
$[\lceil a/2\rceil,\lfloor2a\rfloor]$ lies below $V_n$ for all large $n$.
On this interval the ratios $x_{a,b}$ are bounded above by a fixed constant
$C_0$.  Choose $\kappa_->0$ so small that
$e^{-\kappa_-C_0}\ge3/4$.  The interval contains
$3a/2+O(1)$ indices, and hence, after increasing $A_0$,
\[
        \sum_{b\ne a}e^{-\kappa_-x_{a,b}}>a-1.
\]
For the opposite inequality, the reverse Potter bound gives, for $\kappa\ge1$,
\[
\begin{aligned}
        \sum_{b<a}e^{-\kappa x_{a,b}}
        &\le C a\int_0^1e^{-c\kappa u^{\gamma+\beta}}\dd u
        \le Ca\kappa^{-1/(\gamma+\beta)},\\
        \sum_{a\le b\le V_n}e^{-\kappa x_{a,b}}
        &\le C a\int_1^\infty e^{-c\kappa u^\beta}\dd u
        \le Ca\kappa^{-1/\beta}.
\end{aligned}
\]
For $b>V_n$, monotonicity and (i) give
\[
        x_{a,b}\ge x_{a,V_n}
        \ge c(V_n/U_n)^\beta
        =c e^{\beta h_n}
        =c(\log n)^{K_0\beta}.
\]
Because $K_0\beta>2$,
\[
        \sum_{b>V_n}e^{-\kappa x_{a,b}}
        \le n\exp\{-c\kappa(\log n)^{K_0\beta}\}=o(a)
\]
uniformly for $a\ge A_0$ and fixed $\kappa>0$.  Choose a sufficiently large
fixed $\kappa_+$ so that the first two sums at $\kappa_+$ are together at most
$a/2$, and then take $n$ large enough that the last sum is at most $a/4$.
After increasing $A_0$ once more, the total is less than $a-1$.  The
choices above may be made with fixed margins: for some $c_0>0$,
\[
        \mu_a(\kappa_-/\lambda_{n,a})\ge(1+c_0)a,
        \qquad
        \mu_a(\kappa_+/\lambda_{n,a})\le(1-c_0)a.
\]
Since the sum is continuous and strictly decreasing in $\kappa$, (iii)
follows.

For (iv), the contribution of $b<a$ is at most $a$, since monotonicity gives
$x_{a,b}\le1$.  For $a\le b\le V_n$, dyadic summation using (ii) gives
\[
\begin{aligned}
&\sum_{a\le b\le V_n}x_{a,b}^{\,j}e^{-\kappa x_{a,b}}\\
&\qquad\le Ca\sum_{m\ge0}
        2^{m(j+1/\beta)}e^{-c\kappa2^m}
        \le C_ja
\end{aligned}
\]
uniformly for $\kappa\ge\kappa_-/4$.  On $b>V_n$, the preceding lower bound
on $x_{a,b}$ and the elementary inequality
$x^je^{-\kappa x}\le C_{j,\kappa_-}e^{-(\kappa/2)x}$ for large $x$ give an
$o(a)$ contribution.  This proves the upper bounds.  Restricting to a fixed
subinterval of $[a,2a]$ gives $ca$ terms for which $x_{a,b}$ stays in a fixed
compact subset of $(0,\infty)$, proving the lower bounds for $j=0,1,2$.

Part (v) follows from (iv) after putting $\kappa=\lambda_{n,a}t$.  The lower
variance bound and the final nondegeneracy assertion follow by restricting to
the same fixed subinterval of $[a,2a]$.
\end{proof}

\begin{lemma}[Likelihood-ratio tail sum]\label{lem:global-likelihood-tail}
There are constants $C,c>0$ such that, uniformly under the hypotheses of Lemma
\ref{lem:global-endpoint-package}, for every $M\ge e^2$ and every
$\kappa\in[\kappa_-/2,2\kappa_+]$,
\[
\sum_{\substack{b:\lambda_{n,b}>\lambda_{n,a}}}
(x_{a,b}-1)e^{-\kappa x_{a,b}}
M^{-1/(x_{a,b}-1)}
\le Ca e^{-c\sqrt{\log M}}.
\]
\end{lemma}

\begin{proof}
Put $L=\log M$.  For $x>1$ and
$\kappa\in[\kappa_-/2,2\kappa_+]$,
\[
\begin{aligned}
        \kappa x+\frac{L}{x-1}
        &=\frac{\kappa x}{2}
          +\left(\frac{\kappa x}{2}+\frac{L}{x-1}\right)\\
        &\ge \frac{\kappa x}{2}
          +2\sqrt{\frac{\kappa Lx}{2(x-1)}}
        \ge \frac{\kappa x}{2}+c\sqrt L.
\end{aligned}
\]
Therefore
\[
        (x-1)e^{-\kappa x}M^{-1/(x-1)}
        \le C e^{-c\sqrt{\log M}}x e^{-(\kappa/2)x}.
\]
Summing this inequality and applying Lemma
\ref{lem:global-endpoint-package}(iv) with $j=1$ and
$\kappa/2\in[\kappa_-/4,\kappa_+]$ proves the claim.  This argument includes
the entire rate range and is uniform in $M$.
\end{proof}

\subsection{A quantitative one-dimensional saddle}

For fixed $a$, let
\[
        S_a(t)=\sum_{b\ne a}\xi_b(t),
        \qquad
        \xi_b(t)\sim\operatorname{Bernoulli}
        (e^{-\lambda_{n,b}t})
\]
independently.  Thus $I_{n,a}=1$ is obtained by integrating the event
$S_a(t)=a-1$ against the density of $T_{n,a}$.

\begin{lemma}[Quantitative endpoint saddle]\label{lem:global-one-saddle}
There are constants $\rho,c,C>0$ such that, uniformly for
$A_0\le a\le U_n$,
\[
        p_{n,a}
        =\frac{\lambda_{n,a}e^{-\lambda_{n,a}t_a^*}}
        {D_a(t_a^*)}
        \left(1+O\left(a^{-\rho}
        +e^{-c\sqrt{\log(a+2)}}\right)\right).
\]
Put
\[
        u=\lambda_{n,a}\sqrt a\,(t-t_a^*),
        \qquad
        L_a=(\log(a+2))^{1/4}.
\]
Under the Palm law $\mathcal L(T_{n,a}\mid I_{n,a}=1)$,
\[
        \Pp(|u|>L_a\mid I_{n,a}=1)
        \le Ce^{-c\sqrt{\log(a+2)}}.
\]
Finally, whenever $|u|\le L_a$, uniformly in $b\ne a$ and
$s\in\{0,1\}$,
\[
        \frac{
        \Pp(S_a(t)-\xi_b(t)=a-1-s)}
        {\Pp(S_a(t)=a-1)}
        =1+O(a^{-\rho}).
\]
\end{lemma}

\begin{proof}
Suppress $n$ and write
\[
        q_b(t)=e^{-\lambda_bt},
        \qquad
        \mu(t)=\sum_{b\ne a}q_b(t),
        \qquad
        v(t)=\sum_{b\ne a}q_b(t)(1-q_b(t)).
\]
In the scaled neighborhood
$\lambda_at\in[\kappa_-/2,2\kappa_+]$, Lemma
\ref{lem:global-endpoint-package} gives
\[
        v(t)\asymp a,
        \qquad
        -\mu'(t)\asymp a\lambda_a,
        \qquad
        |\mu^{(j)}(t)|\le Ca\lambda_a^j
        \quad(j=2,3,4),
\]
and at least $ca$ of the $q_b(t)$ lie in a fixed compact subinterval of
$(0,1)$.

We first prove a uniform local expansion.  Let
\[
        \psi_t(\theta)=
        \Ee e^{i\theta(S_a(t)-\mu(t))}.
\]
The nondegenerate Bernoulli block gives, for $|\theta|\le\pi$,
\[
        |\psi_t(\theta)|\le e^{-ca\theta^2}.
\]
Indeed,
$|1-q+qe^{i\theta}|^2=1-4q(1-q)\sin^2(\theta/2)$, and
$\sin^2(\theta/2)\ge c\theta^2$ on $[-\pi,\pi]$.  Uniformly for
$|\theta|\le\theta_0$,
\[
        \log\psi_t(\theta)
        =-\frac12v(t)\theta^2+O(a|\theta|^3).
\]
Fourier inversion, split at $|\theta|=a^{-2/5}$, therefore gives
\begin{equation}
\begin{aligned}
        \Pp(S_a(t)=\ell)
        &=\frac{1}{\sqrt{2\pi v(t)}}
        \exp\left\{-\frac{(\ell-\mu(t))^2}{2v(t)}\right\}
        +O(a^{-1})
\end{aligned}
\label{eq:global-one-local-expansion}
\end{equation}
uniformly for $|\ell-\mu(t)|\le L_a\sqrt a$ in the central window.  On the
inner Fourier interval, the integral of the cubic error is
$O(a\int |\theta|^3e^{-ca\theta^2}\dd\theta)=O(a^{-1})$; the complementary
Fourier integral is exponentially small.  The same estimate holds after
deleting any one summand, with its own mean and variance.

The variance derivative satisfies
\[
        |v'(t)|
        \le \sum_{b\ne a}\lambda_b e^{-\lambda_bt}
        =\lambda_a\sum_{b\ne a}x_{a,b}e^{-\kappa x_{a,b}}
        \le Ca\lambda_a,
        \qquad \kappa=\lambda_at,
\]
by Lemma \ref{lem:global-endpoint-package}(iv).  Hence, if $|u|\le L_a$,
Taylor's theorem gives
\[
        \frac{a-1-\mu(t)}{\sqrt{v(t)}}
        =c_a u+O\left(\frac{1+u^2}{\sqrt a}\right),
\]
where $c_a$ is bounded above and below by positive constants, and
\[
        \frac{v(t)}{v(t_a^*)}=1+O\left(\frac{1+|u|}{\sqrt a}\right).
\]
The Gaussian main term in \eqref{eq:global-one-local-expansion} is at least
$a^{-1/2}e^{-CL_a^2}$.  Hence its absolute $O(a^{-1})$ error is a relative
$O(a^{-\rho})$ error for some fixed $\rho>0$, because
$L_a^2=\sqrt{\log(a+2)}=o(\log a)$.  Deleting one summand changes the mean and
variance by at most one, so the ratio of the two Gaussian main terms differs
from one by
\[
        O\left(\frac{1+|a-1-\mu(t)|}{a}\right)
        =O\left(\frac{L_a}{\sqrt a}\right).
\]
After decreasing $\rho$, this proves the final assertion of the lemma.

We also need a local upper bound.  Put $h=a-1-\mu(t)$ and let
\[
        K_t(\theta)=\log\Ee\exp\{\theta(S_a(t)-\mu(t))\}.
\]
For $|\theta|\le\theta_0$, bounded Bernoulli summands and Lemma
\ref{lem:global-endpoint-package}(iv) give
\[
        K_t''(\theta)=\Var_\theta S_a(t)\le Ca,
        \qquad K_t(0)=K_t'(0)=0,
\]
and therefore $K_t(\theta)\le Ca\theta^2$.  If $|h|\le c_0a$, choose
$\theta=\delta h/a$, with $\delta>0$ sufficiently small.  Exponential tilting
gives
\[
\begin{aligned}
        \Pp(S_a(t)=a-1)
        &=e^{-\theta h+K_t(\theta)}
          \Pp_\theta(S_a(t)=a-1)\\
        &\le Ca^{-1/2}
          \exp\left\{-c\frac{h^2}{a}\right\}.
\end{aligned}
\]
Here the maximal atom under $\Pp_\theta$ is $O(a^{-1/2})$: the tilt is bounded,
so the block of $ca$ Bernoulli parameters in a fixed compact subset of
$(0,1)$ remains nondegenerate, and the same Fourier estimate used above
applies.  If $c_0a<|h|\le Ca$, use instead a fixed tilt
$\theta=\delta\operatorname{sgn}(h)$; choosing $\delta$ sufficiently small
gives exponent at most $-c|h|\le-c'a$, which is bounded above by
$-c''h^2/a$.  Thus, throughout the fixed scaled neighborhood,
\begin{equation}
        \Pp(S_a(t)=a-1)
        \le Ca^{-1/2}\exp\left\{-c\frac{h^2}{a}\right\}.
\label{eq:global-one-gaussian-upper}
\end{equation}
The construction of $\kappa_-$ and $\kappa_+$ in Lemma
\ref{lem:global-endpoint-package} in fact gives fixed positive margins at the
two bracket points.  Monotonicity of $\mu$ therefore implies $|h|\ge ca$
outside the scaled neighborhood, and Bernstein's inequality makes that
integrated contribution exponentially small.

Put
\[
        v_*=v(t_a^*),
        \qquad D_*=D_a(t_a^*),
        \qquad
        w=\frac{D_*}{\sqrt{v_*}}(t-t_a^*).
\]
On $|u|\le L_a$, equivalently $|w|\le C L_a$, Taylor's theorem and
\eqref{eq:global-one-local-expansion} give
\[
\begin{aligned}
&\lambda_ae^{-\lambda_at}
 \Pp(S_a(t)=a-1)\dd t\\
&\quad=\frac{\lambda_ae^{-\lambda_at_a^*}}{D_*}
        \frac{e^{-w^2/2}}{\sqrt{2\pi}}
        \left(1+O(a^{-\rho})\right)\dd w,
\end{aligned}
\]
after decreasing $\rho$ once more.  The error includes the Taylor remainders,
which are polynomially small uniformly on the chosen polylogarithmic window.
By \eqref{eq:global-one-gaussian-upper}, the remainder of the fixed scaled
neighborhood contributes at most
\[
        C\frac{\lambda_ae^{-\lambda_at_a^*}}{D_*}e^{-cL_a^2},
\]
and the region outside that neighborhood is exponentially smaller.  Therefore
\[
\begin{aligned}
        p_{n,a}
        &=\int_0^\infty \lambda_ae^{-\lambda_at}
        \Pp(S_a(t)=a-1)\dd t\\
        &=\frac{\lambda_ae^{-\lambda_at_a^*}}{D_*}
        \left(1+O\left(a^{-\rho}+e^{-cL_a^2}\right)\right).
\end{aligned}
\]
Since $L_a^2=\sqrt{\log(a+2)}$, this is the first assertion.  Dividing the
same central-tail estimate by the saddle asymptotic proves the Palm
concentration bound.
\end{proof}

The preceding lemma and Lemma \ref{lem:endpoint-rv-sums} give, uniformly on
endpoint ranges whose lower endpoint tends to infinity and whose upper endpoint
is $o(n)$,
\[
        p_{n,a}=\frac{c_\gamma+o(1)}{a}.
\]
We shall also use the global bound
\[
        p_{n,a}\le\frac{C}{a},
        \qquad 1\le a\le n,
\]
which follows by exposing the death process and applying Lemma
\ref{lem:endpoint-partial-sum} at the transition with $a$ alive labels.

\begin{lemma}[Logarithmic order of the mean]\label{lem:global-mean-order}
There are constants $0<c<C<\infty$ such that, for all sufficiently large $n$,
\[
        c\log n\le m_n\le C\log n.
\]
\end{lemma}

\begin{proof}
The global point bound gives the upper estimate.  For the lower estimate,
Lemma \ref{lem:global-endpoint-package} and Lemma
\ref{lem:global-one-saddle} imply, after increasing a fixed lower cutoff, that
\[
        p_{n,a}\ge c/a,
        \qquad A_1\le a\le U_n.
\]
Indeed, the saddle prefactor is comparable to $1/a$, and the relative error
tends to zero.  Since
$\log U_n=\log n-O(\log\log n)$, summing over this interval proves the lower
bound.
\end{proof}

\subsection{The swap law is asymptotically Palm}

\begin{proposition}[Quantitative swap--Palm approximation]\label{prop:swap-palm}
There are constants $C,c,\rho>0$ such that, for all sufficiently large $n$ and
$A_0\le a\le U_n$,
\[
        \varepsilon_{n,a}:=
        d_{\TV}(\nu_{n,a},\mu_{n,a}^\star)
        \le C\left(a^{-\rho}+e^{-c\sqrt{\log(a+2)}}\right).
\]
In particular,
\[
        \sum_{a=1}^{U_n}\frac{\varepsilon_{n,a}}a\le C.
\]
\end{proposition}

\begin{proof}
Fix $a$ and suppress $n$.  Put
$t_*=t_a^*$, $\kappa_*=\lambda_at_*$, and $k=a-1$.  Conditional on
$T_a=t$, define
\[
        B_b=\one_{\{T_b>t\}},
        \qquad
        N(t)=\sum_{b\ne a}B_b.
\]
Thus $I_a=1$ is the event $N(t)=k$.  For $b\ne a$, put
\[
        H_b(t,T_b)=
        \exp\{-(\lambda_a-\lambda_b)(T_b-t)\},
        \qquad H_a=1,
\]
so that $R_a=\sum_bH_b$.

A direct integration gives
\[
        \Ee[H_b\mid T_a=t]
        =\frac{\lambda_b}{\lambda_a}
        e^{(\lambda_a-\lambda_b)t}.
\]
Therefore
\[
\begin{aligned}
        M_a(t):=\Ee[R_a\mid T_a=t]
        &=\frac{e^{\lambda_at}}{\lambda_a}
        \sum_{b=1}^n\lambda_be^{-\lambda_bt}\\
        &=1+\frac{e^{\lambda_at}}{\lambda_a}D_a(t).
\end{aligned}
\]
Let
\[
        \eta_a=a^{-\rho_0}+e^{-c_0\sqrt{\log(a+2)}},
\]
where $\rho_0,c_0$ are chosen from Lemma \ref{lem:global-one-saddle}.
That lemma and the identity
\[
        \frac{\lambda_ae^{-\lambda_at_*}}{D_a(t_*)}M_a(t_*)
        =1+\frac{\lambda_ae^{-\lambda_at_*}}{D_a(t_*)}
\]
give
\[
        p_aM_a(t_*)=1+O(\eta_a).
\]
Moreover,
\[
        \frac{\dd}{\dd t}\log M_a(t)
        =\lambda_a-
        \frac{\sum_b\lambda_b^2e^{-\lambda_bt}}
        {\sum_b\lambda_be^{-\lambda_bt}},
\]
so Lemma \ref{lem:global-endpoint-package}(iv) gives
$|\frac{\dd}{\dd t}\log M_a(t)|\le C\lambda_a$ in the saddle
neighborhood.  Consequently, on
\[
        \mathcal C_a(t)=
        \{|\lambda_a\sqrt a(t-t_*)|\le L_a\},
\]
we have
\[
        p_aM_a(t)
        =1+O\left(\eta_a+\frac{L_a}{\sqrt a}\right).
\]

We next compare conditioning on the exact Bernoulli count with the
unconditioned center.  For $s\in\{0,1\}$ and $b\ne a$, let
\[
        A_{b,s}=\Ee[H_b\one_{\{B_b=s\}}\mid T_a=t].
\]
Then
\[
\begin{aligned}
&\Ee[H_b\mid T_a=t,N(t)=k]\\
&\quad=A_{b,1}
        \frac{\Pp(N(t)-B_b=k-1)}{\Pp(N(t)=k)}
        +A_{b,0}
        \frac{\Pp(N(t)-B_b=k)}{\Pp(N(t)=k)}.
\end{aligned}
\]
The deleted-summand assertion of Lemma \ref{lem:global-one-saddle} makes both
ratios $1+O(a^{-\rho_1})$, uniformly in $b$, throughout the central window.
Since all terms are nonnegative and $H_a=1$ is deterministic,
\[
        \Ee[R_a\mid T_a=t,N(t)=k]
        =M_a(t)(1+O(a^{-\rho_1})).
\]

We now control fluctuations of $R_a$.  Let
\[
        B_a=a^{1/8},
        \qquad
        \overline H_b=H_b\wedge B_a,
        \qquad
        \overline R_a=\sum_b\overline H_b.
\]
If $\lambda_b\le\lambda_a$, then
$H_b\le e^{\lambda_at}$, which is bounded in the central window, so such an
index does not contribute to $(H_b-B_a)_+$ for large $a$.  If
$x_b=\lambda_b/\lambda_a>1$ and $\kappa=\lambda_at$, direct integration gives
\[
        \Ee[(H_b-B_a)_+\mid T_a=t]
        =(x_b-1)e^{-\kappa x_b}B_a^{-1/(x_b-1)}.
\]
Lemma \ref{lem:global-likelihood-tail} therefore yields
\[
        \sum_b\Ee[(H_b-B_a)_+\mid T_a=t]
        \le Ca e^{-c\sqrt{\log a}}.
\]
This estimate survives conditioning on $N(t)=k$.  Indeed, for
$Y_b=(H_b-B_a)_+$,
\[
\begin{aligned}
&\Ee[Y_b\mid T_a=t,N(t)=k]\\
&\quad=\sum_{s=0}^1
 \Ee[Y_b\one_{\{B_b=s\}}\mid T_a=t]
 \frac{\Pp(N(t)-B_b=k-s)}{\Pp(N(t)=k)}
 \le C\Ee[Y_b\mid T_a=t],
\end{aligned}
\]
by the same deleted-summand ratio bound.  Summing over $b$ gives
\begin{equation}
        \Ee[R_a-\overline R_a\mid T_a=t,N(t)=k]
        \le Ca e^{-c\sqrt{\log a}}.
\label{eq:global-conditioned-truncation-tail}
\end{equation}

Conditional on $T_a=t$ and $N(t)=k$, the random set
\[
        \mathcal S=\{b\ne a:B_b=1\}
\]
has law
\[
        \Pp(\mathcal S=S\mid |\mathcal S|=k)
        \propto\prod_{b\in S}\frac{q_b}{1-q_b},
        \qquad q_b=e^{-\lambda_bt}.
\]
This is a product Bernoulli measure conditioned on one cardinality.  Product
Bernoulli measures are strongly Rayleigh, and single-cardinality conditioning
preserves this property \cite[Corollary 4.18]{BBL2009}.  Strongly Rayleigh
measures have the stochastic covering property
\cite[Proposition 2.2]{PemantlePeres2014}, so the concentration theorem
\cite[Theorem 3.1]{PemantlePeres2014} applies.

Given $\mathcal S$, the clocks are independent with the corresponding one-sided
truncated exponential laws.  Define
\[
        g_b^+(t)=\Ee[\overline H_b\mid T_a=t,B_b=1],
        \qquad
        g_b^-(t)=\Ee[\overline H_b\mid T_a=t,B_b=0]
\]
for $b\ne a$, and
\[
        G(S)=1+\sum_{b\in S}g_b^+(t)
        +\sum_{\substack{b\ne a\\b\notin S}}g_b^-(t).
\]
Both $g_b^+$ and $g_b^-$ lie in $[0,B_a]$.  Hence, for arbitrary subsets
$S,S'$,
\[
        |G(S)-G(S')|
        \le B_a|S\triangle S'|.
\]
Thus $G/B_a$ is Lipschitz one for Hamming distance.  Pemantle--Peres
concentration gives
\[
        \Pp(|G-\Ee G|>u\mid T_a=t,N(t)=k)
        \le2\exp\left\{-\frac{u^2}{8kB_a^2}\right\},
\]
and therefore
\begin{equation}
        \Ee[|G-\Ee G|\mid T_a=t,N(t)=k]
        \le CB_a\sqrt a.
\label{eq:global-G-concentration}
\end{equation}

Conditional on $\mathcal S$, the truncated clock contributions are independent,
and $0\le\overline H_b\le B_a$.  Consequently,
\[
\begin{aligned}
        \Var(\overline R_a\mid\mathcal S,T_a=t)
        &\le\sum_b\Ee[\overline H_b^2\mid\mathcal S,T_a=t]\\
        &\le B_aG(\mathcal S).
\end{aligned}
\]
Since
$\Ee G=\Ee[\overline R_a\mid T_a=t,N(t)=k]=O(a)$, conditional Cauchy--Schwarz
gives
\begin{equation}
        \Ee[|\overline R_a-G|\mid T_a=t,N(t)=k]
        \le C\sqrt{B_aa}.
\label{eq:global-clock-fluctuation}
\end{equation}
Combining the conditional mean comparison,
\eqref{eq:global-conditioned-truncation-tail},
\eqref{eq:global-G-concentration}, and
\eqref{eq:global-clock-fluctuation}, and using $B_a=a^{1/8}$, yields
\[
\begin{aligned}
&\Ee[|R_a-M_a(t)|\mid T_a=t,N(t)=k]\\
&\qquad\le Ca\left(a^{-\rho_2}+a^{-3/8}
        +e^{-c\sqrt{\log a}}\right).
\end{aligned}
\]
Since $p_a=O(a^{-1})$, the last estimate and the central estimate for
$p_aM_a(t)$ imply, for some $\rho_3>0$,
\[
        \Ee[|p_aR_a-1|\mid T_a=t,I_a=1]
        \le C\left(a^{-\rho_3}+e^{-c\sqrt{\log a}}\right)
\]
throughout the central window.

It remains to remove its complement.  Define the central event on an output
configuration by
\[
        \mathcal C_a=
        \{|\lambda_a\sqrt a\,(t_a-t_*)|\le L_a\}.
\]
Lemma \ref{lem:global-one-saddle} gives
\[
        \Pp(\mathcal C_a^c\mid I_a=1)
        \le Ce^{-cL_a^2}.
\]
Under $\nu_a$, the output coordinate $t_a$ is the $a$-th largest input clock;
write this order statistic as $O_a$.  At
$t_\pm=t_*\pm L_a/(\lambda_a\sqrt a)$, Taylor's theorem and Lemma
\ref{lem:global-endpoint-package}(v) show that the expected number of clocks
above $t_+$ is at most $a-cL_a\sqrt a$, while the expected number above $t_-$
is at least $a+cL_a\sqrt a$.  Bernstein's inequality therefore gives
\[
        \nu_a(\mathcal C_a^c)
        =\Pp(|\lambda_a\sqrt a(O_a-t_*)|>L_a)
        \le Ce^{-cL_a^2}.
\]
The likelihood-ratio identity gives
\[
        p_a\Ee[R_a\one_{\mathcal C_a^c}\mid I_a=1]
        =\nu_a(\mathcal C_a^c).
\]
Using $|p_aR_a-1|\le p_aR_a+1$ on $\mathcal C_a^c$, we conclude that
\[
        \Ee[|p_aR_a-1|\mid I_a=1]
        \le C\left(a^{-\rho_3}
        +e^{-c\sqrt{\log(a+2)}}\right).
\]
Lemma \ref{lem:swap-likelihood} proves the first assertion.  Finally,
\[
        \sum_{a\ge2}a^{-1-\rho_3}<\infty,
        \qquad
        \int_2^\infty\frac{e^{-c\sqrt{\log x}}}{x}\dd x<\infty,
\]
and the finitely many indices below $A_0$ are absorbed into the constant.
\end{proof}

\subsection{The swap changes the count only through a two-cycle}

Let $J_{n,a}$ be the indicator that $a$ belongs to a nontrivial two-cycle of
$\tau_n$, and put $q_{n,a}=\Pp(J_{n,a}=1)$.

\begin{lemma}[Exact effect of the rank swap]\label{lem:swap-count-effect}
For every no-tie clock configuration,
\[
        F_n(\mathcal T_{n,a}T)=F_n+1-I_{n,a}+J_{n,a}.
\]
In particular,
\[
        |F_n+1-F_n(\mathcal T_{n,a}T)|=I_{n,a}+J_{n,a}.
\]
\end{lemma}

\begin{proof}
If $a$ is already fixed, the map does nothing, $I_{n,a}=1$, and
$J_{n,a}=0$.  Suppose $a$ is not fixed, and let $b$ occupy terminal rank $a$.
Interchanging the clocks of $a$ and $b$ exchanges their ranks and leaves every
other rank unchanged.  It fixes $a$.  It fixes $b$ as well precisely when the
old rank of $a$ was $b$, namely when $a$ and $b$ formed a two-cycle.  This gives
the signed identity.  Since $I_{n,a}$ and $J_{n,a}$ are mutually exclusive,
the absolute-value identity follows.
\end{proof}

\begin{lemma}[Two-cycle transition bound]\label{lem:two-cycle-bound}
There is $C<\infty$ such that, for $1\le a<b\le n$,
\[
        \Pp(\tau_n(a)=b,\ \tau_n(b)=a)
        \le C\min\left\{\frac1{ab},
        \frac{\lambda_{n,a}}{b\lambda_{n,b}}\right\}.
\]
\end{lemma}

\begin{proof}
Expose the increasing exponential race as a pure-death process.  When the alive
set is $S$, the next deleted coordinate is $j\in S$ with probability
$\lambda_{n,j}/\sum_{c\in S}\lambda_{n,c}$.  The two-cycle event requires that
$a$ be deleted at the transition from $b$ alive labels to $b-1$, and that $b$
subsequently be deleted at the transition from $a$ alive labels to $a-1$.

At level $b$, any alive set of size $b$ has total rate at least
$\sum_{j=1}^b\lambda_{n,j}\ge c_\Sigma b\lambda_{n,b}$ by Lemma
\ref{lem:endpoint-partial-sum}.  Hence the conditional probability of deleting
$a$ is at most
\[
        C\frac{\lambda_{n,a}}{b\lambda_{n,b}}.
\]
At level $a$, if $b$ is still alive, the total rate is at least
\[
        \lambda_{n,b}+\sum_{j=1}^{a-1}\lambda_{n,j}.
\]
Moreover,
\[
        \sum_{j=1}^{a-1}\lambda_{n,j}
        \ge(c_\Sigma a-1)\lambda_{n,a}
        \ge c'a\lambda_{n,a}
\]
for all sufficiently large $a$; the finitely many smaller values are absorbed
into the constant.  Thus the conditional probability of deleting $b$ at level
$a$ is at most
\[
        C\min\left\{1,
        \frac{\lambda_{n,b}}{a\lambda_{n,a}}\right\}.
\]
Multiplying the two conditional bounds proves the claim.
\end{proof}

\begin{lemma}[Weighted two-cycle summability]\label{lem:two-cycle-sum}
With $U_n,V_n$ as above,
\[
        \sum_{a\le U_n}p_{n,a}q_{n,a}=O(1),
        \qquad
        \sum_{a>U_n}p_{n,a}q_{n,a}=O(\log\log n).
\]
\end{lemma}

\begin{proof}
For an unordered pair $s<\ell$, write
\[
        P_{s,\ell}=
        \Pp(\tau_n(s)=\ell,\tau_n(\ell)=s).
\]
Since $p_{n,a}\le C/a$,
\[
\begin{aligned}
        \sum_{a\le U_n}p_{n,a}q_{n,a}
        &=\sum_{s<\ell}
        \left(p_{n,s}\one_{\{s\le U_n\}}
        +p_{n,\ell}\one_{\{\ell\le U_n\}}\right)P_{s,\ell}\\
        &\le C\sum_{s\le U_n}\frac1s
        \sum_{\ell>s}P_{s,\ell}.
\end{aligned}
\]
For $\ell\le V_n$, Potter's bound gives
\[
        \frac{\lambda_{n,s}}{\lambda_{n,\ell}}
        \le C(s/\ell)^\beta.
\]
Lemma \ref{lem:two-cycle-bound} therefore bounds the summand after the factor
$1/s$ by
\[
        C\min\left\{\frac1{s^2\ell},
        \frac{s^{\beta-1}}{\ell^{1+\beta}}\right\}.
\]
For fixed $s$, split at $\ell=s^{1+1/\beta}$.  Below this point the first term
sums to $O(\log(s+1)/s^2)$; above it the second term sums to $O(s^{-2})$.
These bounds remain valid if the splitting point lies outside $(s,V_n]$.
Summing over $s$ gives a finite constant.

For $\ell>V_n$, monotonicity and Potter's bound give
\[
        \frac{\lambda_{n,s}}{\lambda_{n,\ell}}
        \le\frac{\lambda_{n,s}}{\lambda_{n,V_n}}
        \le C(s/V_n)^\beta.
\]
Hence these pairs contribute at most
\[
\begin{aligned}
        C\sum_{s\le U_n}\frac1s
        \left(\frac{s}{V_n}\right)^\beta
        \sum_{\ell>V_n}\frac1\ell
        &\le C\log(n/V_n)
        \left(\frac{U_n}{V_n}\right)^\beta=o(1).
\end{aligned}
\]
This proves the first estimate.  The second follows from $q_{n,a}\le1$:
\[
        \sum_{a>U_n}p_{n,a}q_{n,a}
        \le C\sum_{a>U_n}\frac1a
        =O(\log(n/U_n))=O(\log\log n).
\]
\end{proof}

\subsection{Proof of the global theorem}

\begin{proof}[Proof of Theorem \ref{thm:global-endpoint-poisson}]
Apply Lemma \ref{lem:approx-palm-stein} with
$W=F_n$, $X_a=I_{n,a}$, and
\[
        Y^{(a)}=F_n(\mathcal T_{n,a}T).
\]
By Lemma \ref{lem:swap-count-effect},
\[
        \Ee|F_n+1-Y^{(a)}|=p_{n,a}+q_{n,a}.
\]
The first Stein term is therefore
\[
        \frac{1-e^{-m_n}}{m_n}
        \sum_{a=1}^n p_{n,a}(p_{n,a}+q_{n,a}).
\]
Since $p_{n,a}\le C/a$,
\[
        \sum_a p_{n,a}^2=O(1).
\]
Lemma \ref{lem:two-cycle-sum} gives
\[
        \sum_a p_{n,a}q_{n,a}=O(\log\log n).
\]
By Lemma \ref{lem:global-mean-order}, the first Stein term is
$O(\log\log n/\log n)$.

For the approximate-Palm term, data processing for total variation gives
\[
 d_{\TV}\bigl(\mathcal L(F_n(\mathcal T_{n,a}T)),
 \mathcal L(F_n\mid I_{n,a}=1)\bigr)
 \le d_{\TV}(\nu_{n,a},\mu_{n,a}^\star)=\varepsilon_{n,a}.
\]
Therefore Proposition \ref{prop:swap-palm} gives
\[
\begin{aligned}
        \sum_{a\le U_n}p_{n,a}\varepsilon_{n,a}
        &\le C\sum_{a\le U_n}\frac1a
        \left(a^{-\rho}+e^{-c\sqrt{\log(a+2)}}\right)\\
        &\le C.
\end{aligned}
\]
On the remaining range, use $\varepsilon_{n,a}\le1$ and $p_{n,a}\le C/a$:
\[
        \sum_{a>U_n}p_{n,a}\varepsilon_{n,a}
        =O(\log\log n).
\]
Lemma \ref{lem:global-mean-order} therefore bounds the second Stein term by
\[
        O\left(m_n^{-1/2}\log\log n\right)
        =O\left(\frac{\log\log n}{\sqrt{\log n}}\right).
\]
Combining the two estimates proves the total-variation bound.

The exact asymptotic $m_n\sim c_\gamma\log n$ is Theorem
\ref{thm:endpoint-fixed-universality}.  If $Z_n\sim\Pois(m_n)$, then
$(Z_n-m_n)/\sqrt{m_n}\Rightarrow N(0,1)$.  Total-variation convergence
transfers this limit from $Z_n$ to $F_n$.  For the Sukhatme profile,
$\gamma=1$ and $c_1=e^{-1}$.
\end{proof}

\begin{remark}[No growing-dimensional dissociation is needed]\label{rem:no-high-order-dissociation}
The proof does not require uniform factorization of joint fixed-point
probabilities for sets of cardinality comparable to $\log n$.  The rank
transposition produces an approximate Palm coupling one coordinate at a time.
The only direct interaction that can change the fixed-point count is a two-cycle,
and its weighted contribution is summable.  Thus the formerly conjectured
high-order dissociation statement is strictly stronger than what is needed for
global Poisson approximation.
\end{remark}

% END ARCHIVED BLOCK: global-endpoint-poisson

\end{document}